\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Near-optimal quantum block decoding from logical parities},pdfauthor={Yan Ru Pei},pdfkeywords={quantum error correction, stabilizer codes, maximum-likelihood decoding, parity queries, tensor networks}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_2}
\newcommand{\E}{\mathbb E}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\bfseries Near-optimal quantum block decoding\\from logical parities}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\doi{10.5281/zenodo.25134109}}
\begin{document}
\maketitle

\begin{abstract}
A stabilizer code encoding $k$ qubits has $4^k$ logical Pauli classes at a fixed syndrome. We give a deterministic decoder that uses $O(k^3/\epsilon^2)$ exact logical parity expectations to attain conditional block failure at most $1+\epsilon$ times optimal, for $0<\epsilon\le1$. The same queries give a lower bound within that factor of the achieved risk. For sparse stabilizer generators, a second calculation recovers an exact maximizer whenever its posterior mass is at least $\epsilon/(1+\epsilon)$. Assuming OpenAI's Boolean tensor contraction bound, the running time is $\poly(I,1/\epsilon)\,2^{O(n/\sqrt{\log n})}$ for input bit length $I$ and $n\ge2$ qubits at arbitrary rate, with total generator weight $O(n)$, a supported perfect syndrome and independent Pauli noise of bounded rational description. In the parity oracle model alone we prove a sharp transition. For any law on $r\ge1$ bits with a point of mass at least one half, finding a mode takes exactly $2r-1$ deterministic adaptive queries in the worst case. Any fixed relaxation below half requires exponentially many queries.
\end{abstract}

\section{The cost of choosing a logical class}

Two physical errors with the same syndrome can require different corrections. They can also differ by a stabilizer, in which case one correction works for both. At a measured syndrome the decoder should therefore choose the class with the largest \emph{total} posterior probability. For a code encoding $k$ qubits, computing the probability of one class still leaves a choice among $4^k$ possibilities. This distinction matters at positive rate, where $k$ grows linearly with the block length.

Write the class as a string of $r=2k$ bits. Suppose we can evaluate the probability that any selected subset of those bits has odd sum. How many of these evaluations suffice to choose a correction? Predicting each bit by its own majority can fail. For example, put probabilities $0.40,0.35,0.25$ on $00,11,10$, respectively. The two majorities give $10$, the least likely of the three strings.

\paragraph{Relative failure.}
For every supported syndrome and $0<\epsilon\le1$, we choose a class with failure probability at most $1+\epsilon$ times the optimum using a fixed list of $O(r^3/\epsilon^2)$ exact parity queries (Theorem~\ref{thm:risk}). The key is to estimate the probability of \emph{disagreement} with a proposed string. Hash collisions can hide a disagreement, but can never create one. This gives relative control even when the optimal failure probability is tiny. We use the same answers to search prefixes without scanning the full space. If every class has probability below $\epsilon/(1+\epsilon)$, the guarantee permits any answer. In particular it does not approximate an exponentially small success probability to relative error.

\paragraph{Sparse codes.}
A parity can involve every logical bit. Pulling it back to physical faults still adds at most one sign per fault to a syndrome sum. The prefix search retains every class of mass at least $\epsilon/(1+\epsilon)$. For stabilizer codes we can score each listed class separately using the generators. This gives exact decoding whenever the most probable class reaches the threshold above, without a gap condition between the top two classes. Section~\ref{sec:sparse} gives the reductions to bounded-width inference and to linear-size counting. Assuming the contraction bound of OpenAI~\cite{openai}, the time is subexponential in the number of physical qubits for sparse generators when input length and $1/\epsilon$ grow polynomially.

\paragraph{Exact selection.}
For $r\ge1$, with parity queries alone, a strict majority atom can be found in $r$ queries. If the largest atom may equal one half, exactly $2r-1$ adaptive queries suffice and are necessary. Below half, an arbitrarily small change in a single unseen Fourier coefficient can switch a unique mode. Section~\ref{sec:exact} proves these bounds and characterizes the fixed query sets at equality by binary intersecting codes. The lower bounds apply to arbitrary distributions accessed only through parities. A decoder given an explicit code has more information.

\paragraph{Precedents.}
Farrelly et al.~\cite[Theorem 1 of the preprint]{farrelly} recover a joint optimum from sufficiently concentrated single-qubit marginals. Cao et al.~\cite{review} discuss the growing output space in quantum maximum-likelihood decoding. Given posterior samples and exact class scores, the best of several samples already gives a randomized route to a heavy mode~\cite[Lemma 2]{bhatt}. Our access to the distribution is deterministic.

The prefix search comes from the Fourier learning method of Kushilevitz and Mansour~\cite{km} and the heavy-output list of Schwarz and Van den Nest~\cite[Theorem 10]{svn}. In particular, the additive estimate needed to generate the list follows by applying the biased-average bound of \cite[Lemma 4.7]{km} to the characteristic function restricted to prefix masks. Its Fourier coefficients are the prefix probabilities and sum to one. Scavino Alfaro~\cite[Lemma 12]{scavino} uses small bias to estimate a specified logical failure event. We use one-sided estimates throughout a search over the possible answers, obtaining a lower bound on the optimum together with a correction. We give the argument in full.

\section{A correction and a lower bound}\label{sec:risk}

Let $Y$ have an arbitrary law $p$ on $\F^r$, $r\ge1$. For $a\in\F^r$ set
\[
 \chi_a(x)=(-1)^{a\cdot x},\qquad \phi(a)=\E\chi_a(Y).
\]
A query returns $\phi(a)$ exactly. Equivalently it returns the probability $(1-\phi(a))/2$ of odd parity. Put $R(x)=1-p(x)$, $p_*=\max_x p(x)$ and $R_*=1-p_*$. A mode is any maximizer of $p$. Query counts allow free exact arithmetic and comparison. For $r=0$ return the empty label and $b=0$ without a query.

\begin{theorem}[Relative block failure]\label{thm:risk}
For $0<\epsilon\le1$, a deterministic algorithm using $O(r^3/\epsilon^2)$ parity queries fixed by $r,\epsilon$ alone returns $y$ and $b$ with
\begin{equation}\label{eq:bracket}
 b\le R_*\le R(y)\le(1+\epsilon)b .
\end{equation}
With $O(1/\epsilon)$ additional, adaptive evaluations of individual probabilities $p(x)$, it decides whether $p_*\ge\tau=\epsilon/(1+\epsilon)$ and, if so, returns a mode and the exact optimal risk.

If the probabilities have a common denominator of at most $B$ bits and $\epsilon$ is rational, the time and space outside the oracles are polynomial in $r,B,1/\epsilon$ and the bit length of $\epsilon$.
\end{theorem}

\begin{proof}
Write $p_j(x)=\Pr(Y_{1:j}=x)$ for $x\in\F^j$. We first construct numbers $U_j(x)$, evaluable on demand from the same table of oracle answers, with
\begin{equation}\label{eq:hash}
 0\le U_j(x)-p_j(x)\le\delta(1-p_j(x)),\qquad \delta=\tau/4.
\end{equation}
Choose the smallest power of two $q\ge r/\delta$. Identify the field $\mathbb F_q$ with a binary vector space by a fixed basis. For $t\in\mathbb F_q$ define
\[
 h_{j,t}(x)=x_1+x_2t+\cdots+x_jt^{j-1}.
\]
This map is binary linear. For each $j,t$ we can tabulate the entire distribution of $h_{j,t}(Y_{1:j})$ with $q$ queries. Indeed, writing $A$ for the binary matrix of the map padded by zero columns to width $r$, the probability of bin $u$ is
\[
 \Pr(AY=u)=q^{-1}\sum_{v\in\F^{\log_2 q}}(-1)^{v\cdot u}\phi(A^\mathsf{T}v).
\]
For each outcome the average of the characters is one if $AY=u$ and zero otherwise, by pairing opposite signs.

Let $U_j(x)$ be the average over $t$ of the probability of the bin containing $x$. The contribution of $x$ is exactly $p_j(x)$. For any other prefix $x'$, the difference polynomial is nonzero with degree at most $j-1$. Its at most $j-1$ roots give a contribution at most $(j-1)p_j(x')/q$. Summing proves \eqref{eq:hash}.

Starting at the empty string, extend each retained prefix by both bits. At depth $j$ keep only children $x$ with $U_j(x)\ge\tau$. Every prefix of a string of probability at least $\tau$ survives, since its true mass is at least $\tau$. Conversely every survivor has mass at least $\tau-\delta=3\tau/4$, so each level contains at most $4/(3\tau)$ survivors.

Let $D$ be the final list and put
\[
 M=\max\bigl(\{\tau\}\cup\{U_r(x):x\in D\}\bigr),\qquad b=1-M.
\]
Every omitted string has mass less than $\tau$, hence $p_*\le M$. If $D$ is nonempty take $y$ maximizing $U_r$ on $D$. The bound on the \emph{other} mass in \eqref{eq:hash} gives
\[
 b=1-U_r(y)\ge(1-\delta)R(y)\ge R(y)/(1+\epsilon).
\]
If $D$ is empty, any label (including any supplied feasible label) works since $(1+\epsilon)(1-\tau)=1$. This proves \eqref{eq:bracket}, including when $R_*=0$. With point evaluations, choose a most probable member of $D$ if available. This can only improve the risk. The list contains every mode if $p_*\ge\tau$, so checking it also decides the promise. If the greatest score reaches $\tau$, return $b=1-p(y)$. Otherwise keep the previous bound and, for an empty list, the fallback label.

There are $rq^2$ probes, with $q<8r/\tau$. A field representation can be found in time polynomial in $q$ by trying monic binary polynomials of degree $\log_2 q$ and trial-dividing up to half that degree. Existence follows from the finite field theorem. If $d$ is the common denominator, all the transform and averaging sums have reduced denominators dividing $dq^2$, with numerators of $O(B+\log q)$ bits. The algorithm can reduce after each operation without knowing $d$. Threshold comparisons also use the input bits of $\epsilon$.
\end{proof}

The list generation needs only additive accuracy. The upper estimate in \eqref{eq:hash} serves a second purpose. Its error shrinks with the failure probability of the candidate, which is exactly the scale required in \eqref{eq:bracket}. No lower bound on the optimal risk enters the algorithm.

\section{From parity queries to sparse sums}\label{sec:sparse}

Consider $m$ binary faults $u$ with weights $W(u)=\prod_f w_f(u_f)$. Each factor depends on a bounded number of bits and has integer entries in $\{0,\ldots,C\}$ for fixed $C\ge1$. Condition on $Hu=s$ with positive total weight, and take $Y=Lu$ for an arbitrary binary matrix $L$ with $r$ rows. An affine offset is absorbed by relabeling. For the size parameter $N\ge2$ assume that $m$, the number of rows and nonzeros of $H$, and the number of factors are all $O(N)$. We take rational $0<\epsilon\le1$. The input bit length $I$ includes the explicit matrix $L$, the bit and row lists and the encoding of $\epsilon$. All sparsity and local size constants are fixed.

\begin{theorem}[Detector sums]\label{thm:detector}
In this model \eqref{eq:bracket} can be achieved by a deterministic reduction to $\poly(I,1/\epsilon)$ scalar Boolean tensor contractions, each of bounded degree with $O(N)$ wires. Alternatively, the reduction uses counts of satisfying assignments of width-at-most-three CNFs with $O(N)$ variables and clauses. The remaining time and space are $\poly(I,1/\epsilon)$.

Given a width-$w$ tree decomposition of the primal graph of the bounded-arity expansion below, time and space $\poly(I,1/\epsilon)2^{O(w)}$ suffice, including the decomposition in the input.
\end{theorem}

\begin{proof}
For a binary mask $v$ on faults put
\[
 Z(v)=\sum_{Hu=s} W(u)(-1)^{v\cdot u}.
 \qquad\text{Then}\qquad
 \phi(a)=Z(L^\mathsf{T}a)/Z(0).
\]
Compute $L^\mathsf{T}a$ before constructing the network. Even if the rows of $L$ are dense, the product of unary signs adds at most $m$ factors. In contrast, imposing all rows of $L$ at once could exceed the wire budget.

Expand each parity check as a chain of binary XOR gates with fixed output, pinning a single bit directly and using a scalar for an empty check. These constraints and the local weights form a bounded-arity factor system with $O(N)$ occurrences. Include a unary factor one for an isolated bit so it is summed. To form a network, join the occurrences of each bit by equality tensors of degree at most three, using an all-ones vector for a single occurrence. Identity subdivisions make the graph bipartite. All auxiliary bits are uniquely determined on a valid assignment. The sums have absolute value at most $2^m C^{\#\text{factors}}$, so centered residues modulo a power of two with $O(N)$ bits suffice. The conditional probabilities have common denominator $Z(0)$.

For a counting reduction, compute the parity $v\cdot u$ by a further XOR chain and count the two output values separately. For each weight factor introduce a private binary integer of constant length constrained to be less than its value. This gives exactly $w_f(u_f)$ choices, including none for a zero weight. Each local test has a constant-size Boolean circuit. Use fan-in at most two and impose gate equivalences by forbidding each invalid input-output tuple with a clause of width at most three. Fix the required outputs and declare even the unused input bits. Gate variables then have unique extensions, and subtraction of the two counts gives $Z(v)$.

For the width bound, use the factor system before constructing equality trees. Its primal graph joins bits occurring in a common factor. Every factor fits in a bag since the subtrees of its variables intersect pairwise. To see this, root the decomposition and take the deepest among their top vertices. Each other subtree contains that vertex on the path from its own top to a point of intersection. Assign each factor to one containing bag. At each bag multiply its factors and the child tables and sum out bits absent from its parent. The running intersection property confines each eliminated bit to that subtree, so induction gives the exact sum at the root. Each bag uses at most $2^{w+1}$ assignments. Absolute counting bounds every partial sum or product by $2^{O(N)}$. Unary signs fit in existing bags.
\end{proof}

A listed label has a solution of $Hu=s,\ Lu=y$ since it has positive conditional mass. In the empty-list case we can choose any solution of $Hu=s$ and use its label. Elimination thus produces a syndrome-consistent representative if required. A correction need not be a positive-probability fault. A zero-bit readout has one label and risk zero.

\subsection{Exact scoring with sparse stabilizer generators}

Ignore global phases and write a Pauli on $n$ qubits as $(x,z)\in\F^{2n}$. The commutation form is $x\cdot z'+z\cdot x'$. Let $S$ be the span of commuting stabilizer generators. A perfect syndrome specifies their commutators with the error. For $k=n-\dim S$ the difference of any two errors with the same syndrome belongs to $S^\perp$, and the two errors are equivalent precisely when the difference belongs to $S$. Thus the logical labels at each syndrome form a translate of $S^\perp/S$, of dimension $2k$.

\begin{theorem}[Sparse stabilizers]\label{thm:code}
Suppose the generators have total weight $O(n)$ and errors on different qubits are independent, with rational Pauli probabilities of bounded bit length per qubit. For any supported perfect syndrome, Theorem~\ref{thm:detector}'s contraction and counting reductions apply with $N=\max(2,n)$ to the full logical Pauli class. They also support the exact mode test and recovery in Theorem~\ref{thm:risk}. There is no restriction on $k/n$.
\end{theorem}

\begin{proof}
Keep an independent subset of the supplied generators, retaining the corresponding syndrome bits. The discarded values are forced on a supported syndrome. The commutator matrix $H$ has $O(n)$ nonzeros. Extend the selected basis of $S$ first to a basis of $S^\perp$ and then to the ambient space. Let $L$ extract the $2k$ coefficients added in the first extension. Within a syndrome this distinguishes exactly the desired classes. Clearing denominators at each qubit gives bounded integer weights on two bits, allowing arbitrary dependence of the two components at that qubit.

For an individual label $y$, find a representative $e_y$ by elimination. With $g_1,\ldots,g_{n-k}$ the selected original generators, its unnormalized mass is
\begin{equation}\label{eq:class}
 \sum_{c\in\F^{n-k}} W\left(e_y+\sum_i c_i g_i\right).
\end{equation}
Independence counts each error exactly once. Compute the two arguments at each qubit by XOR chains from the relevant $c_i$ and the fixed representative bits. Total generator weight bounds all occurrences by $O(n)$. Applying the same local weight and summation constructions and dividing by $Z(0)$ gives the point probabilities. The dense change of basis was used only in preprocessing.
\end{proof}

\subsection{The conditional running time}

\begin{corollary}\label{cor:time}
Assume the Boolean tensor contraction bound in \cite[Theorem D.1]{openai}. The algorithms of Theorems~\ref{thm:detector} and~\ref{thm:code} take
\[
 \poly(I,1/\epsilon)\,2^{O(N/\sqrt{\log N})}
\]
bit operations and polynomial space in $I,1/\epsilon$. Alternatively a deterministic $2^{o(N)}$ algorithm for counting solutions of linear-size 3-CNFs gives $\poly(I,1/\epsilon)2^{o(N)}$ time with the counter's space plus polynomial overhead.
\end{corollary}

\begin{proof}
Use the cited theorem with size parameter a sufficiently large constant times $N$, truncation length one and modulus $2^{P_0}$ greater than twice the absolute counting bound. Here $P_0=O(N)$. Use actual occurrence counts to size the networks and precision, so their descriptions have length polynomial in $I$. Space is reused between calls. The networks are bipartite, have linear size and bounded degree, and their local entries are computable in polynomial time. This meets the degree cap (the size parameter to the power $9/10$ rounded up) and the uniform entry condition. Each call returns the exact signed integer after centered lifting. The alternative follows from the two parity counts and the class counts above.
\end{proof}

The input to the corollary is an external complexity bound. The reductions and query bounds stand independently. For related counting results see also Anthropic~\cite{anthropic} and Bhattacharjee~\cite[Theorem 7.12]{deep} on classical sparse parity checks. Finding a closest word in a classical coset optimizes over individual words. Here we sum within a class as in \eqref{eq:class} and select among classes. D'Souza~\cite{erasure} considers another task, averaging the optimal risk over flagged erasure sets. Our algorithm takes a particular observed syndrome. Averaging inequality~\eqref{eq:bracket} does bound the decoder's overall risk relative to optimal, but does not compute that average.

\section{Exact recovery from parities alone}\label{sec:exact}

In this section the distribution on $\F^r$ is arbitrary. The only information is an exact parity oracle and a promise $p_*\ge\alpha$. Queries may depend on previous answers. The task is to output any one mode, and we count deterministic worst-case queries without charging for arithmetic. In particular there is no point-probability oracle.

\begin{theorem}[The half-mass boundary]\label{thm:exact}
For $r\ge1$ and $0<\alpha\le1$, let $Q(r,\alpha)$ be the minimum worst-case number of queries. Then
\[
\begin{aligned}
 Q(r,\alpha)&=r &&(\alpha>1/2),\\
 Q(r,1/2)&=2r-1,\\
 2^{r-1}\le Q(r,\alpha)&\le 2^r-1 &&(0<\alpha<1/2).
\end{aligned}
\]
\end{theorem}

\begin{proof}
Write $\chi_j(y)=(-1)^{y_j}$ and $\mu_j=\E\chi_j(Y)$. If a point $x$ carries at least half the mass, each nonzero $\mu_j$ has sign $\chi_j(x)$. A strict majority makes all $r$ signs nonzero. Conversely, fewer than $r$ probes on a point mass leave a nonzero common kernel vector, and translating the point by that vector preserves the transcript.

\smallskip\noindent
\emph{At equality, an adaptive upper bound.}
Query all $r$ single bits. If $\mu_i=0$ for some $i$, then $p(x)=1/2$ and every other support point differs from $x$ in bit $i$. The untied bits alone need not resolve the tie. For example, the two laws
\[
 \tfrac14(2,1,0,1),\qquad \tfrac14(1,2,1,0)
\]
in order $00,01,10,11$ have identical single-bit marginals but different unique modes.

Use the tied coordinate $i$ as an anchor. Query $i$ XOR $j$ for \emph{every} $j\ne i$. Almost surely $\chi_i(Y)\chi_i(x)=2\mathbf 1_{\{Y=x\}}-1$, so
\begin{equation}\label{eq:anchor}
 \E[\chi_i(Y)\chi_j(Y)]
 =\chi_i(x)\bigl(\chi_j(x)-\mu_j\bigr)
 =\chi_i(x)\chi_j(x)(1-|\mu_j|).
\end{equation}
Thus each nondeterministic bit is known relative to $i$. If any $j$ satisfies $0<|\mu_j|<1$, its majority fixes its value in $x$ and hence orients the anchor. If there is no such $j$, every bit is either deterministic or tied. All mass off $x$ must then lie at the point obtained by flipping exactly its tied bits. Either orientation gives a mode. This proves the $2r-1$ upper bound.

\smallskip\noindent
\emph{At equality, the lower bound.}
Consider a uniform pair $\{0,z\}$ for which a mask $a$ returns zero if $a\cdot z=1$ and one otherwise. Answer every new linearly independent mask by zero, imposing $a\cdot z=1$. For each dependent mask the preceding equations already determine its dot product with $z$, so answer accordingly. The independent equations are consistent and force $z\ne0$ once the rank is positive.

If the terminal rank lies strictly between zero and $r$, translate the pair by any nonzero common kernel vector. It differs from $z$, so the two pairs are disjoint and give the same answers. At rank zero even point masses are indistinguishable. At rank $r$, fewer than $2r-1$ queries would leave at most $r-2$ masks with nonzero answers. Their common kernel contains $z$ and has dimension at least two. Translating by a vector in that kernel outside $\{0,z\}$ again gives a disjoint pair. The zero answers are unchanged by every translation. In each case the adaptive transcript is identical and no output works for both laws.

\smallskip\noindent
\emph{Below half.}
Let $e_1$ denote the first basis vector. Mix the uniform law on $\{0,e_1\}$ with a proportion $\lambda$ of the uniform law on the cube. Choose rational $0<\lambda<1$ small enough that the two maxima of the resulting law $p_0$ exceed $\alpha$. Run the algorithm on this law. Among the $2^{r-1}$ masks with $a\cdot e_1=1$, suppose some $a$ was never queried. For rational $0<c<\lambda$ put
\[
 p_\pm(y)=p_0(y)\pm c\,2^{-r}\chi_a(y).
\]
Both laws are positive and normalized. By orthogonality only coefficient $a$ changes, so the algorithm follows the same transcript on both. Their unique modes are $0$ and $e_1$, respectively. This gives the lower bound. Inverting the full transform gives the upper bound since $\phi(0)=1$.
\end{proof}

Dunjko~\cite[Sec.~4.2]{dunjko} uses an unseen parity to hide a support constraint from moment queries. Here the perturbation splits a tie between two large atoms while keeping full support. The lower bound does not depend on vanishing success probabilities.

\begin{theorem}[Fixed queries at equality]\label{thm:fixed}
At $\alpha=1/2$, a fixed list of masks suffices for every law with $p_*\ge1/2$ if and only if
\begin{equation}\label{eq:intersection}
 \text{for all nonzero }z,w\in\F^r\text{ some mask }a
 \text{ satisfies } a\cdot z=a\cdot w=1 .
\end{equation}
Equivalently the map $x\mapsto (a\cdot x)_a$ over the listed masks is injective and its image is an intersecting code.
\end{theorem}

\begin{proof}
If \eqref{eq:intersection} fails with $z=w$, point masses at zero and $z$ agree on the list. If it fails with $z\ne w$, the uniform laws on $\{0,z+w\}$ and $\{z,w\}$ have identical answers. Indeed a row hits at most one of $z,w$, giving either a common zero parity or a balanced pair.

Conversely, fix a mode $x$. Every nonzero expectation imposes the linear equation $\chi_a(x)=\operatorname{sign}\phi(a)$. Solve these equations. If the solution is unique it is $x$. Otherwise let $z\ne0$ lie in their homogeneous kernel. Every row hitting $z$ must be balanced, and at least one exists. Hence $p(x)=1/2$. For each other support point $y$, every row hitting $z$ also hits $y+x$, and therefore misses $y+x+z$. Condition~\eqref{eq:intersection} forces $y+x=z$. This holds for every nonzero kernel vector. The solution set is precisely the equiprobable pair, so either solution works.
\end{proof}

The geometry in \eqref{eq:intersection} is classical~\cite{cohen,borello}. For example $5r$ independent uniform masks miss a specified pair with probability at most $(3/4)^{5r}$. The union bound over fewer than $4^r$ pairs is below one, proving existence of linear-size fixed lists.

\section{Scope}

The two access models explain why the exponential lower bound and the short-list decoder coexist. In an explicit stabilizer problem the generator sum supplies a class score even when two leading classes differ by an arbitrarily small amount. With parities alone the algorithm can still bound the loss incurred by choosing between them. Computing a single parity can itself be costly. The contraction estimate gives no practical latency bound. A remaining question is whether one can remove the mass threshold for exact decoding of explicitly given sparse codes while retaining subexponential time.

\paragraph{AI assistance.}
OpenAI Codex contributed to the mathematical arguments, literature search, writing and proof review. A separate AI review identified an error in the half-mass algorithm. Equation~\eqref{eq:anchor} gives the corrected step.

\end{document}